\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{pfaffian-cycle-permutation}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{pfaffian-cycle-permutation}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\definecolor{ink}{HTML}{174D56}
\definecolor{accent}{HTML}{9B3815}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,numbered=no]{conjecturenn}

\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{pfaffian-cycle-permutation}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{pfaffian-cycle-permutation}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{pfaffian-cycle-permutation}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{pfaffian-cycle-permutation}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@CH67\endcsname{%
  Gary Chartrand and Frank Harary.
  \href{https://www.numdam.org/item/AIHPB_1967__3_4_433_0/}{\emph{Planar permutation graphs}}.
  Ann. Inst. H. Poincar\'e Sect.~B \textbf{3}(4) (1967), 433--438.}
\expandafter\def\csname paper@GRV26\endcsname{%
  Jan Goedgebeur, Jarne Renders and Steven Van Overberghe.
  \href{https://doi.org/10.1090/mcom/4247}{\emph{Generation of cycle permutation graphs and permutation snarks}}.
  Math. Comp., published online (2026).}
\expandafter\def\csname paper@LP86\endcsname{%
  L\'aszl\'o Lov\'asz and Michael D. Plummer.
  \href{https://doi.org/10.1016/S0304-0208(08)X7172-5}{\emph{Matching Theory}}.
  North-Holland Math. Stud. \textbf{121}, Ann. Discrete Math. \textbf{29}.
  North-Holland, Amsterdam (1986).}
\expandafter\def\csname paper@NT08\endcsname{%
  Serguei Norine and Robin Thomas.
  \href{https://doi.org/10.1007/s00493-008-2231-2}{\emph{Pfaffian labelings and signs of edge colorings}}.
  Combinatorica \textbf{28}(1) (2008), 99--111.}
\expandafter\def\csname paper@T06\endcsname{%
  Robin Thomas.
  \href{https://doi.org/10.4171/022-3/47}{\emph{A survey of Pfaffian orientations of graphs}}.
  In: Proceedings of the International Congress of Mathematicians, Madrid 2006, Vol.~III, 963--984.
  Eur. Math. Soc., Z\"urich (2006).}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\rA}{\mathrm{A}}
\newcommand{\rB}{\mathrm{B}}
\newcommand{\Hfive}{H_{5}}
\newcommand{\Hna}{H_{9\mathrm{a}}}
\newcommand{\Hnb}{H_{9\mathrm{b}}}
\newcommand{\Hth}{H_{13}}
\newcommand{\rs}[1]{\texttt{#1}}
\newcommand{\prog}[1]{\texttt{#1}}
\newcommand{\tower}[2]{\rs{#1}/\rs{#2}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\set}[1]{\{#1\}}
\newcommand{\subhd}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\crefname{equation}{}{}
\allowdisplaybreaks[2]

\title[Graph Puzzles IV.8-preview: Pfaffian orientations]{Graph Puzzles IV.8-preview: Pfaffian orientations of cycle permutation graphs}
\author{Nikolay Ulyanov + AI-Slop}
\date{28 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles IV.8-preview: Pfaffian orientations of cycle permutation graphs},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
Norine and Thomas conjectured that every $2$-connected cubic Pfaffian
graph is $3$-edge-colourable. We prove the conjecture for cycle
permutation graphs, that is, for loopless cubic graphs whose vertices
partition into two induced circuits called rims. Consequently, no
permutation snark is Pfaffian. The proof is computer-assisted.
In a Pfaffian graph with odd rims, we can direct the rims so that the
cyclic orders of the spokes in every perfect matching satisfy a sign rule.
If the graph has no Hamilton circuit, there are three spokes such that
for each pair the directed distances along the two rims have the same
parity. Among all perfect matchings whose spokes contain some such
triple, choose one whose set of spokes is minimal by inclusion.
It has nine or thirteen spokes, arranged in one of three ways. A
finite search establishes this using partial cyclic orders that
represent rims of every
length. For two of the three arrangements a $3$-edge-colouring of a
graph with $18$ or $26$ vertices extends to the whole graph. For the
third we choose the nine spokes by lexicographically minimising eight
distances and combine a second finite computation on the remaining
spokes with two-colour exchanges across cuts of size six and seven.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

\narrowmeasure
Graphs are finite and loopless and may have parallel edges. A
\emph{circuit} is a connected $2$-regular subgraph, so two parallel
edges form a circuit of length two. A \emph{Tait colouring} of a cubic
graph is a proper edge-colouring with three colours.

Let $G$ be a graph with an even number of vertices, and fix an
orientation of $G$ and a linear order of its vertices. The
\emph{sign} of a perfect matching $\set{u_1v_1,\ldots,u_kv_k}$, where
the edge $u_iv_i$ is directed from $u_i$ to $v_i$, is the sign of the
permutation that takes the vertex order to the list
$u_1,v_1,\ldots,u_k,v_k$. It is the same for every order in which the
edges are listed. The orientation is \emph{Pfaffian} if all perfect
matchings of $G$ have the same sign. Another vertex order multiplies
every sign by the same factor, and the orientation is Pfaffian if and
only if every even circuit $C$ for which $G-V(C)$ has a perfect
matching contains an odd number of edges directed along each of its
two senses of traversal. See Lov\'asz and
Plummer~\bothcite[-2.6cm]{LP86}, Theorem~8.3.2. The same comparison
applies to a digon, where equal signs require the two parallel edges
to have the same tail. A graph is \emph{Pfaffian} if
it has a Pfaffian orientation. Reversing the edges at one vertex
changes every sign, so one may ask for all signs to be positive, as
Norine and Thomas~\bothcite[-0.2cm]{NT08} do. By a theorem of Kasteleyn every
planar graph is Pfaffian \citep[Theorem~1.3]{NT08}.

\begin{conjecturenn}[Norine and Thomas {\citep[Conjecture~1.4]{NT08}}]
Every $2$-connected cubic Pfaffian graph has a Tait colouring.
\end{conjecturenn}

For planar graphs the conjecture is the Four Colour Theorem in the
form given by Tait. For simple graphs this is also Conjecture~1.2 in
the survey of Thomas~\bothcite[-0.9cm]{T06}, which notes that the Petersen graph
is not Pfaffian.

A \emph{display} of a cubic graph $G$ consists of two disjoint induced
circuits that together cover $V(G)$. These circuits are the
\emph{rims}, and the remaining edges, the \emph{spokes}, form a
perfect matching between the rims. The two rims have the same length.
A cubic graph with a display is a \emph{cycle permutation graph}.
Chartrand and Harary~\bothcite[0.5cm]{CH67} introduced this construction for
simple graphs. A cycle permutation graph without a Tait colouring is a
\emph{permutation snark}; the Petersen graph is the smallest one, and
Goedgebeur, Renders and Van Overberghe~\bothcite[1.0cm]{GRV26} generated all
permutation snarks with at most $46$ vertices. A cycle permutation
graph is $2$-connected, because the deletion of a vertex leaves the
rest of its rim joined by spokes to the other rim.

\begin{theorem}\label{thm:main}
Every Pfaffian cycle permutation graph has a Tait colouring.
\end{theorem}

\begin{corollary}\label{cor:snarks}
No permutation snark is Pfaffian.
\end{corollary}

\Cref{thm:main} makes no assumption on the order, the girth or the
cyclic connectivity of the graph.

If the rims have even length, colour the spokes with one colour and
the edges of each rim alternately with the two others. From now on the
rims have odd length $n$. Give the two ends of each spoke the same
label and fix a direction of each rim. A perfect matching is
determined by its set of spokes, and we call the label sets that arise
in this way \emph{supports}. \Cref{lem:sign} shows that the graph is
Pfaffian exactly when the directions of the rims can be chosen so
that, for every support $S$, the permutation relating the cyclic
orders of $S$ on the two rims has sign $(-1)^{(\abs{S}-1)/2}$. This is
the only form in which the Pfaffian orientation is used.

Join two labels when the distances between them along the two rims,
measured from one of the labels to the other in the chosen directions,
have the same parity. In a Pfaffian graph with a display and without
a Hamilton circuit, no two labels are consecutive on both rims, and a
certain configuration of four labels is absent (\Cref{lem:square}). For two
cyclic orders with these two properties the graph just defined has a
triangle (\Cref{lem:triangle}). We then take a support $H$ that is
minimal among the supports containing a triangle. \Cref{prop:small}
states that the two cyclic orders of $H$ are, up to symmetry, one of
three explicit pairs, which have $9$, $9$ and $13$ labels and are
denoted by $\Hna$, $\Hnb$ and $\Hth$. The remaining labels lie between
consecutive labels of $H$ on each rim, in even numbers, and pairing
them consecutively on each rim arranges them in circuits
(\Cref{sec:win}). Suppose that the cubic graph on $H$ has a Tait
colouring in which, for each of these circuits, the rim edges that
stand for the intervals met by the circuit receive at most two
colours. Then the colouring extends to $G$ (\Cref{lem:missing}). This happens for $\Hna$ and $\Hth$. For $\Hnb$
we choose the support so that certain eight distances are
lexicographically least, and show that the remaining labels are
confined in one of four ways (\Cref{prop:reduction}). In three of them
a cut of six or seven edges separates a fixed part of the graph, and
two-colour exchanges give a Tait colouring (\Cref{sec:cut}). The
fourth contradicts the sign rule (\Cref{sec:fifteen}).

Three steps of the proof use finite computations. The first, in the
proof of \Cref{lem:triangle}, examines $3{,}367$ five-tuples of words
up to rotation and checks the $1{,}684$ cases of odd order.
The second proves \Cref{prop:small}
by a search with about twelve million states. A state specifies the
two orders of some labels of $H$ and, for each interval between them,
whether the number of further labels there is zero, one, a positive
even number or an odd number that is at least three; one state thus
stands for supports of every size, and the search ends because no
state with fifteen specified labels survives. The third, used in
\Cref{lem:easy} and \Cref{prop:reduction}, concerns sequences of at
most six consecutive labels of one of the circuits mentioned above.
Such a list of sequences contains every sequence that occurs in $G$
and possibly others, so each time an argument needs a sequence to
occur in $G$ we say why it does. For each computation we state the
initial objects, the operations and the tests, in enough detail for
the computation to be programmed from the text. The accompanying
programs carry them out in about one minute on a laptop.
\Cref{sec:programs} describes the programs, an independent implementation,
tests on odd rims up to length~$17$ and a Lean formalisation.

\adaptivemeasure
\section{Supports and the sign rule}\label{sec:signs}

An \emph{arrangement} is a pair $(\rA,\rB)$ of cyclic orders of one
finite set $L$ of odd size $n$. The elements of $L$ are the
\emph{labels}, and the two cyclic orders are the \emph{rows}. Each
label has one \emph{slot} on each row. For a row $R$ and labels $x$
and $y$ let $d_R(x,y)\in\set{1,\ldots,n}$ be the number of steps from
$x$ forwards to $y$ on $R$; in particular $d_R(x,x)=n$. For $x\ne y$
we have $d_R(x,y)+d_R(y,x)=n$, so exactly one of the two distances is
odd.

Let $G$ be a cubic graph with a display whose rims have odd length
$n\ge3$. Such a graph is simple. Give the two ends of each spoke the
same label and choose a direction of each rim. Reading the rims in
these directions gives an arrangement, the slots being the vertices,
and every arrangement with at least three labels arises from exactly
one graph with a display. We use the words of the arrangement for $G$
and those of $G$ for an arrangement.

A \emph{support} is a nonempty set $S$ of labels such that, on each
row, the distance from every member of $S$ forwards to the next member
of $S$ is odd. These distances add up to $n$ on each row, so $\abs S$
is odd. On each row an even number of slots lies between two successive
slots of $S$. Let $M_S$ consist of the spokes with labels in $S$ and of
the rim edges that pair these intermediate slots consecutively. Then
$M_S$ is a perfect matching of $G$. Conversely, let $M$ be a perfect
matching of $G$ and $S$ the set of labels of its spokes. The rim edges
of $M$ match the vertices of each rim other than the slots of $S$, so
between two successive slots of $S$ there is an even number of
vertices, and $S\ne\varnothing$ because $n$ is odd. Hence $S$ is a
support and $M=M_S$. The supports thus correspond to the perfect
matchings of $G$.

For a set $S$ of labels of odd size, cut the cyclic orders that $\rA$
and $\rB$ induce on $S$ at arbitrary places and let
$\sgn(\rA|_S,\rB|_S)$ be the sign of the permutation taking the first
list to the second. A cyclic shift of a list of odd length is an even
permutation, so the sign is independent of the cuts. We write
$\inv(\rA|_S,\rB|_S)$ for the number of pairs of labels of $S$ that
stand in opposite orders in the two lists. Its parity is independent
of the cuts, and $\sgn(\rA|_S,\rB|_S)=(-1)^{\inv(\rA|_S,\rB|_S)}$.

\begin{lemma}\label{lem:sign}
Let $G$ be a cubic graph with a display whose rims have odd length.
Then $G$ is Pfaffian if and only if the directions of the two rims can
be chosen so that every support $S$ satisfies
\begin{equation}\label{eq:sign}
  \sgn(\rA|_S,\rB|_S)=(-1)^{(\abs S-1)/2}.
\end{equation}
For such directions the orientation that directs every rim edge
forwards and every spoke from $\rA$ to $\rB$ is Pfaffian.
\end{lemma}

\begin{proof}
Fix directions of the rims, and let $D_0$ be the orientation that
directs every rim edge forwards and every spoke from $\rA$ to $\rB$.
Order the vertices by listing $\rA$ forwards from one of its vertices
and then $\rB$ forwards from one of its vertices. We claim that, for
every support $S$ with $k$ labels, the sign of $M_S$ in $D_0$ is
\begin{equation}\label{eq:matchingsign}
  \sgn(\rA|_S,\rB|_S)\,(-1)^{(k-1)/2}.
\end{equation}
A cyclic shift of either list of $n$ vertices is an even permutation,
so we may start both lists at the slots of one label of $S$. Then
every rim edge of $M_S$ joins two neighbouring entries of the vertex
order and is directed from the earlier to the later. Move these pairs
of neighbouring entries, one pair at a time, to the end of the order.
Each move is an even permutation. The slots of $S$ on $\rA$, in the
order of $\rA$, are now followed by the slots of $S$ on $\rB$, in the
order of $\rB$. Rearranging the second group into the order of the
first is a permutation of sign $\sgn(\rA|_S,\rB|_S)$. Interleaving the
two groups so that the two slots of each label become neighbours takes
$\binom k2$ transpositions of neighbouring entries, and
$\binom k2\equiv(k-1)/2\pmod 2$ because $k$ is odd. The result lists
the edges of $M_S$ tail first, which proves the claim.

For a single label the sign \eqref{eq:matchingsign} is $+1$. Hence all
perfect matchings have the same sign in $D_0$ if and only if
\eqref{eq:sign} holds for every support. This proves the last
assertion of the lemma and one direction of the equivalence.

Conversely, let $D$ be a Pfaffian orientation of $G$. Reversing all
edges at one vertex changes the sign of every perfect matching, so the
resulting orientation is Pfaffian as well. On a rim, such a reversal
changes the directions of two rim edges. As $n$ is odd, exactly one
direction of each rim has an even number of rim edges of $D$ directed
against it; choose these directions. Going once round a rim, we can
then reverse the edges at suitable vertices so that all its edges are
directed forwards. For a label $x$ the matching $M_{\set{x}}$ now
consists of the spoke $x$ and of rim edges directed forwards. By the
computation above its sign is $+1$ if this spoke is directed from
$\rA$ to $\rB$ and $-1$ otherwise. Hence all spokes are directed
alike. If they are directed from $\rB$ to $\rA$, reverse the edges at
every vertex of $\rA$; this keeps the rim edges and reverses the
spokes. We have arrived at $D_0$, which is therefore Pfaffian, and
\eqref{eq:sign} follows from the first part.
\end{proof}

An arrangement \emph{satisfies the sign rule} if \eqref{eq:sign} holds
for each of its supports. The \emph{restriction} of an arrangement to
a support $S$ is the arrangement that the two rows induce on $S$. For
$x,y\in S$ a step of a restricted row corresponds to an odd number of
steps of the original row, so the distance from $x$ to $y$ has the
same parity in the restriction as in the original arrangement.
Consequently the supports of the restriction are the supports of the
original arrangement contained in $S$, and the restriction of an
arrangement satisfying the sign rule satisfies it as well. Reversing
both rows, or exchanging the two rows, preserves the supports and the
signs in \eqref{eq:sign}. Two arrangements are \emph{equivalent} if a
bijection of the label sets carries one to the other, possibly after
one or both of these operations.

\subhd{The agreement graph}
For distinct labels $x$ and $y$ write $x\to y$, and call this an
\emph{arrow} with \emph{tail} $x$ and \emph{head} $y$, if $d_\rA(x,y)$
and $d_\rB(x,y)$ are both odd. The \emph{agreement graph} $N$ has
vertex set $L$, and $x$ and $y$ are adjacent in it if $d_\rA(x,y)$ and
$d_\rB(x,y)$ have the same parity. Two adjacent labels are joined by
exactly one arrow. Restriction to a support preserves $N$ and the
arrows on the labels kept, exchanging the rows preserves the arrows,
and reversing both rows reverses them.

\begin{lemma}\label{lem:agreement}
Let $(\rA,\rB)$ be an arrangement and $N$ its agreement graph.
\begin{enumerate}
\item For every set $S$ of labels of odd size,
\begin{equation}\label{eq:N}
  e(N[S])\equiv\binom{\abs S}2+\inv(\rA|_S,\rB|_S)\pmod 2 .
\end{equation}
\item A support $S$ satisfies \eqref{eq:sign} if and only if $N[S]$
has an even number of edges.
\item The two rows induce the same cyclic order on three labels if and
only if these labels span an odd number of edges of $N$.
\item If the arrangement satisfies the sign rule, there are no labels
$x,y,z$ with $x\to y\to z\to x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Cut both rows, and let $b_x$ be the sum of the two positions of
$x$. If $y$ stands after $x$ in a row, the distance from $x$ to $y$ is
the difference of the positions; otherwise it is this difference
plus~$n$. As $n$ is odd, $d_\rA(x,y)+d_\rB(x,y)\equiv b_x+b_y+i_{xy}
\pmod 2$, where $i_{xy}=1$ if $x$ and $y$ stand in opposite orders in
the two rows and $i_{xy}=0$ otherwise. Hence $x$ and $y$ are adjacent
if and only if $1+b_x+b_y+i_{xy}$ is odd. Summing over the pairs in
$S$, each $b_x$ occurs $\abs S-1$ times, an even number.

(ii) For odd $k$ we have $\binom k2\equiv(k-1)/2\pmod 2$, and
\eqref{eq:sign} states that $\inv(\rA|_S,\rB|_S)\equiv(\abs S-1)/2$.

(iii) Two cyclic orders of three labels agree if and only if the
permutation relating them is even, and $\binom 32$ is odd.

(iv) Let $x\to y\to z\to x$. On each row the three distances from $x$
to $y$, from $y$ to $z$ and from $z$ to $x$ are odd, and their sum is
$n$ or $2n$. It is therefore $n$, so $x,y,z$ follow each other in this
cyclic order on both rows and $\set{x,y,z}$ is a support. It spans
three edges of $N$, contrary to (ii).
\end{proof}

We refer to (iii) as the \emph{triple rule}. By (iv) every triangle of
$N$ is transitive when the sign rule holds: its labels can be named so
that $x\to y$, $y\to z$ and $x\to z$.

\subhd{Links and alternating squares}
A \emph{link} of a row is a pair of labels that are consecutive on it.
A \emph{common link} is a link of both rows. An \emph{alternating
square} consists of four distinct labels $w_0,w_1,w_2,w_3$ such that
$w_0w_1$ and $w_2w_3$ are links of one row and $w_1w_2$ and $w_3w_0$
are links of the other.

\begin{lemma}\label{lem:square}
Let $G$ be a cubic graph with a display whose rims have odd length and
whose arrangement satisfies the sign rule. If the arrangement has a
common link or an alternating square, then $G$ has a Hamilton circuit
and therefore a Tait colouring.
\end{lemma}

\begin{proof}
A Hamilton circuit has even length; colouring its edges alternately
with two colours and the other edges with the third gives a Tait
colouring. If $xy$ is a common link, delete the rim edge joining the
slots of $x$ and $y$ on each rim. The two rims become paths, which the
spokes $x$ and $y$ join to a Hamilton circuit.

Let $w_0,w_1,w_2,w_3$ form an alternating square, with $w_0w_1$ and
$w_2w_3$ links of $\rA$ and $w_1w_2$ and $w_3w_0$ links of $\rB$.
Delete the four corresponding rim edges. Each rim becomes two paths.
On $\rA$ these paths join the slots of $w_1$ and $w_2$ and those of
$w_3$ and $w_0$, or they join $w_1$ to $w_3$ and $w_2$ to $w_0$. On
$\rB$ they join $w_2$ to $w_3$ and $w_0$ to $w_1$, or $w_2$ to $w_0$
and $w_3$ to $w_1$. The four paths and the spokes $w_0,\ldots,w_3$
form a Hamilton circuit unless the paths pair the four labels in the
same way on both rims, that is, unless they join $w_0$ to $w_2$ and
$w_1$ to $w_3$ on both. Suppose this is the case. Going round $\rA$ we
then pass the link $w_0w_1$ from $w_0$ to $w_1$ and the link $w_2w_3$
from $w_3$ to $w_2$, or both in the opposite directions; going round
$\rB$ we pass $w_1w_2$ from $w_1$ to $w_2$ and $w_3w_0$ from $w_0$ to
$w_3$, or both in the opposite directions. Let $Z$ be the circuit of
length eight that visits the slots of $w_0$ and $w_1$ on $\rA$, of
$w_1$ and $w_2$ on $\rB$, of $w_2$ and $w_3$ on $\rA$ and of $w_3$ and
$w_0$ on $\rB$, in this order. The spokes outside $Z$ form a perfect
matching of $G-V(Z)$. In the orientation of \Cref{lem:sign}, exactly
one of the two rim edges of $Z$ on each rim is directed along this
traversal, and so are exactly two of its four spokes. Thus $Z$ has
four edges directed along the traversal, which contradicts the
criterion for Pfaffian orientations quoted in the Introduction.
\end{proof}

\subhd{The counterexample}
In \Cref{sec:tri,sec:min,sec:win,sec:nine,sec:cut,sec:fifteen,sec:close}
we assume that \Cref{thm:main} fails for rims of odd length and fix a
Pfaffian cubic graph $G$ without a Tait colouring, with a display
whose rims have odd length $n$ and are directed as in
\Cref{lem:sign}. Its arrangement $(\rA,\rB)$ satisfies the sign rule.
By \Cref{lem:square} it has neither a common link nor an alternating
square. For $n=3$ any two labels form a common link, so $n\ge5$.

\section{A triangle in the agreement graph}\label{sec:tri}

\begin{lemma}\label{lem:triangle}
Let $(\rA,\rB)$ be an arrangement with $n\ge5$ labels that has neither
a common link nor an alternating square. Then its agreement graph $N$
contains a triangle.
\end{lemma}

The lemma does not involve the sign rule. Its proof occupies this
section. Suppose that $N$ has no triangle.

\subhd{Independent sets}
Let $I$ be an independent set of $N$ with at least three labels. By
the triple rule the two rows induce opposite cyclic orders on every
triple in $I$, hence on $I$. Let $y$ follow $x$ in the cyclic order of
$I$ on $\rA$; then $x$ follows $y$ on $\rB$. As $x$ and $y$ are not
adjacent, $d_\rA(x,y)$ and $d_\rB(x,y)$ have different parities, so
$d_\rA(x,y)$ and $d_\rB(y,x)=n-d_\rB(x,y)$ have the same parity. The
numbers of labels strictly between $x$ and $y$ on $\rA$ and strictly
between $y$ and $x$ on $\rB$ thus have the same parity. They are not
both zero, since $xy$ is not a common link, so their sum is at least
two. Summing over the $\abs I$ pairs of successive labels of $I$ we
obtain $2(n-\abs I)\ge2\abs I$. Hence every independent set of $N$ has
at most $(n-1)/2$ labels; this is clear for sets with at most two
labels. A bipartite graph with $n$ vertices has an independent set
with more than $(n-1)/2$ vertices. So $N$ is not bipartite. Let $C$ be
a shortest odd cycle of $N$. It is an induced cycle of length at least
five.

\subhd{The length of $C$}
Suppose that $C$ has length at least nine. Let $z,u,p,v,w$ be five
successive vertices of $C$, and read both rows from $p$. The triple
$\set{p,u,v}$ spans two edges, so $u$ and $v$ stand in opposite orders
on the two rows. Name the vertices so that $u$ precedes $v$ on $\rA$
and $v$ precedes $u$ on $\rB$. The vertices of $C$ other than
$z,u,p,v,w$ induce a path $T$ with an even number of vertices, at
least four.

Let $t\in V(T)$. The triples $\set{p,t,u}$ and $\set{p,t,v}$ span one
edge each, so $t$ stands on the same side of $u$ on both rows, and on
the same side of $v$ on both rows. Hence $t$ precedes both $u$ and $v$
on both rows or follows both on both rows. If $t$ precedes them and
$t'\in V(T)$ follows them, then $t$ precedes $t'$ on both rows, and
the triple $\set{p,t,t'}$ shows that $t$ and $t'$ are adjacent. A path
contains neither a vertex of degree three nor a circuit of length
four, and $T$ has at least four vertices; so all vertices of $T$ lie
on one side. After reversing both rows and exchanging the names $u,v$
and $z,w$ if necessary, every vertex of $T$ precedes $u$ and $v$ on
both rows.

The triple $\set{p,z,u}$ spans two edges and $\set{p,z,v}$ spans one.
Hence $z$ stands on different sides of $u$ on the two rows and on the
same side of $v$. This leaves two possibilities: on $\rA$ the label
$z$ lies between $u$ and $v$ and on $\rB$ before $v$, or on $\rA$ it
lies after $v$ and on $\rB$ between $v$ and $u$. In the second case
$z$ follows every vertex of $T$ on both rows and is therefore adjacent
to all of them, by the triples $\set{p,t,z}$; but $z$ has only one
neighbour in $T$. In the first case $z$ follows every vertex of $T$ on
$\rA$, so the neighbours of $z$ in $T$ are the vertices of $T$ that
precede $z$ on $\rB$. As $z$ has exactly one neighbour in $T$, this
neighbour is the first vertex of $T$ on $\rB$. In the same way the
neighbour of $w$ in $T$ is the first vertex of $T$ on $\rA$.

Two vertices of $T$ are adjacent if and only if they stand in the same
order on both rows. Direct each edge of $T$ from the vertex that comes
first to the other. A directed path with two edges would have adjacent
ends, so the directions alternate along $T$. The two end-vertices of
$T$ are the neighbours of $z$ and $w$; each is first on one of the
rows and so has its edge directed away from it. A path whose edges
alternate in direction and point away from both end-vertices has an
odd number of vertices, a contradiction. Hence $C$ has length
$m\in\set{5,7}$.

\subhd{The two orders on $C$}
Number the vertices of $C$ by the integers modulo $m$ so that $i$ is
adjacent to $i\pm1$. For an integer $s$ prime to $m$ let $\sigma_s$ be
the cyclic order $0,s,2s,\ldots$ of these labels. The orders that
$\rA$ and $\rB$ induce on $C$ obey the triple rule with respect to the
cycle $C$. An enumeration of the $((m-1)!)^2$ pairs of cyclic orders
shows that exactly four pairs do so: for $m=5$ they are
$(\sigma_1,\sigma_2)$, $(\sigma_2,\sigma_1)$ and the pairs of their
reverses, and for $m=7$ they are $(\sigma_2,\sigma_4)$,
$(\sigma_4,\sigma_2)$ and the pairs of their reverses. The hypotheses
and the conclusion of the lemma are unchanged when both rows are
reversed or when the rows are exchanged. We may therefore assume that
$\rA$ and $\rB$ induce on $C$ the orders $\sigma_1$ and $\sigma_2$ if
$m=5$, and $\sigma_2$ and $\sigma_4$ if $m=7$.

Now let $t$ be a label outside $C$. Its neighbours on $C$ form a set
without two consecutive members. The orders $\sigma_s$ are invariant
under the translations $i\mapsto i+c$, so we may suppose that $t$
follows $0$ in the order induced by $\rA$ on $C\cup\set{t}$. A second
enumeration tries every interval of the second order for $t$ and every
admissible set of neighbours, and keeps the cases in which all triples
containing $t$ obey the triple rule. Three cases remain for each $m$.
In the next table the middle column gives the label of $C$ that
precedes $t$ on $\rB$.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\toprule
m & \text{before $t$ on }\rB & N(t)\cap V(C)\\
\midrule
5 & 1,\ 2,\ 3 & \set{0,2},\ \set{3},\ \set{1,4}\\
7 & 2,\ 3,\ 6 & \set{1,3},\ \set{1,6},\ \set{1,3,6}\\
\bottomrule
\end{array}
\]
A label outside $C$ adjacent to exactly $i-1$ and $i+1$ on $C$ is a
\emph{copy} of $i$. By the table and its translates, a copy of $i$
stands next to $i$ among the labels of $C$ on both rows, before $i$ on
one row and after $i$ on the other. Let $X_i^-$ and $X_i^+$ be the
sets of copies of $i$ that stand before $i$ and after $i$ on $\rA$,
respectively, and put $X_i=X_i^-\cup\set{i}\cup X_i^+$. An
\emph{interval} of a row is the set of labels from a label $i$ of $C$
to the next label $j$ of $C$ on that row, both included.

\subhd{The case $m=7$}
In the third case of the table the labels $t,3,4,5,6$ would form an
odd cycle of length five. Hence every label outside $C$ is a copy.
Each $X_i$ is independent, because its members have the common
neighbour $i+1$. Let $x$ be a copy of $i$ and $y$ a copy of $j\ne i$.
We claim that $x$ and $y$ are not adjacent unless $i$ and $j$ are. If
$x$ and $y$ lie in different intervals on both rows, then for a third
label $k$ of $C$ the labels $x,y,k$ stand in the same cyclic order as
$i,j,k$ on each row; since $x$ and $y$ are adjacent to $k$ exactly
when $i$ and $j$ are, the triple rule gives the claim. If $x$ and $y$
share an interval, then $i$ and $j$ are consecutive on that row, so
they are at distance two or three on $C$. At distance two $x$ and $y$
have a common neighbour on $C$. At distance three an edge $xy$ would
close an odd cycle of length five through the three vertices of $C$
on the longer path between $i$ and $j$. This proves the claim.

Consequently every interval is an independent set. Consider the
interval of $\rA$ from $i$ to $j=i+2$. It consists of $i$, $j$,
$X_i^+$ and $X_j^-$. On $\rB$ the labels of $X_j^-$ stand immediately
after $j$ and those of $X_i^+$ immediately before $i$ among the labels
of $C$, so $\rB$ induces on the interval the cyclic order
$i,j,X_j^-,X_i^+$, each set standing together. The rows induce
opposite cyclic orders on an independent set; hence the interval
reads $i,X_i^+,X_j^-,j$ on $\rA$. The same argument applies to the
intervals of $\rB$. Thus each $X_i$ is a set of consecutive labels on
both rows. Adding to $X_i$ a label of $C$ that is neither $i$ nor
adjacent to $i$ gives an independent set, so the two rows list $X_i$
in opposite orders. If some $X_i$ had two labels, two of them would
form a common link. Hence there are no copies and $n=7$. Then $0,2$
and $6,4$ are links of $\rA=\sigma_2$, and $2,6$ and $4,0$ are links
of $\rB=\sigma_4$: an alternating square.

\subhd{The case $m=5$}
Let $Y_i$ be the set of labels outside $C$ whose only neighbour on $C$
is $i$. By the table, every label outside $C$ lies in some $X_i$ or
$Y_i$, the labels of $Y_i$ lie in the interval of $\rA$ that starts at
$i+2$ and in the interval of $\rB$ that starts at $i-1$, and the
interval of $\rA$ from $i$ to $i+1$ consists of $i$, $i+1$, $X_i^+$,
$X_{i+1}^-$ and $Y_{i+3}$.

Consider the interval of $\rB$ from $i$ to $i+2$. It consists of $i$,
$i+2$, $X_i^-$, $X_{i+2}^+$ and $Y_{i+1}$. All these labels are
adjacent to $i+1$, so they form an independent set, on which the rows
induce opposite cyclic orders. On $\rA$ this set reads
$i,\ i+2,\ X_{i+2}^+,\ Y_{i+1},\ X_i^-$ cyclically, each of the three
sets standing in one interval of $\rA$. Therefore the interval of
$\rB$ reads
\[
  i,\quad X_i^-,\quad Y_{i+1},\quad X_{i+2}^+,\quad i+2 ,
\]
and each of the three sets is listed in the order opposite to that
of~$\rA$. It follows that on $\rB$ each $X_i$ and each $Y_i$ is a set
of consecutive labels, listed in the order opposite to that of $\rA$.

Write the interval of $\rA$ from $i$ to $i+1$ as a word, with the
letter $a$ for the labels of $X_i$, the letter $b$ for those of
$X_{i+1}$ and the letter $c$ for those of $Y_{i+3}$. The word begins
with $a$ and ends with $b$. Two labels with the same letter and no
label of that letter between them are consecutive on $\rB$. Hence the
word has the following two properties.
\begin{enumerate}
\item No two neighbouring letters are equal, since they would give a
common link.
\item Let two neighbouring letters stand at the places $k-1$ and $k$,
and let $p$ and $q$ be the places of the last earlier occurrences of
these two letters, if they exist. Then $p$ and $q$ are not
neighbouring places. Otherwise the labels at the places $p,q,k,k-1$
would form an alternating square, with the links $pq$ and $k(k-1)$ on
$\rA$ and the other two on $\rB$.
\end{enumerate}
Starting from the word $a$ and appending one letter at a time, subject
to (i) and (ii), we obtain $2,4,6,6,2,0$ words of lengths
$2,\ldots,7$. Those ending with $b$ are
\[
  ab,\quad acb,\quad abcb,\quad acab,\quad abacb,\quad acbab,\quad
  acabcb .
\]
The five intervals of $\rA$ are therefore described by five of these
seven words, $U_0,\ldots,U_4$, where $U_i$ describes the interval from
$i$ to $i+1$. The words determine the arrangement. The row $\rA$ is
the concatenation of the five words, the last letter of each being
identified with the first letter of the next. On $\rA$ the set $X_i$
consists, in order, of the inner letters $b$ of $U_{i-1}$, the label
$i$ and the inner letters $a$ of $U_i$, and $Y_{i+1}$ consists of the
inner letters $c$ of $U_{i+3}$. By the description of the intervals of
$\rB$, the row $\rB$ lists $X_0,Y_1,X_2,Y_3,X_4,Y_0,X_1,Y_2,X_3,Y_4$,
each set in the order opposite to that of $\rA$.

A translation of $C$ shifts the five words cyclically. Up to such
shifts there are $3{,}367$ five-tuples of the seven words. The number
of labels is even for $1{,}683$ of them. For each of the remaining
$1{,}684$ five-tuples, which have between $5$ and $25$ labels, the
arrangement just described was formed, and it contains an alternating
square. This contradiction completes the proof of
\Cref{lem:triangle}. \qed

\section{Minimal supports containing a triangle}\label{sec:min}

By \Cref{lem:triangle} the agreement graph of $G$ contains a triangle.
The set of all labels is a support, so there is a support $H$ that is
minimal by inclusion among the supports containing the three labels of
some triangle of $N$. Its restriction is an arrangement that satisfies
the sign rule, contains a triangle, and has no proper support
containing a triangle. We describe an arrangement with $m$ labels by
naming the labels $0,1,\ldots,m-1$ in the order of $\rA$ and giving
the vector $(p_0,\ldots,p_{m-1})$, where $p_i$ is the position of the
label $i$ on $\rB$, counted from $p_0=0$. Let
\begin{align*}
  \Hfive&:\ (0,2,1,4,3), & \Hna&:\ (0,2,4,6,1,8,5,3,7),\\
  \Hnb&:\ (0,2,7,4,8,6,1,5,3), & \Hth&:\ (0,2,11,4,9,6,10,8,12,7,1,5,3).
\end{align*}

\begin{proposition}\label{prop:small}
Let an arrangement satisfy the sign rule, and suppose that its
agreement graph contains a triangle and that no proper support
contains a triangle. Then the arrangement is equivalent to $\Hna$,
$\Hnb$ or $\Hth$.
\end{proposition}

An arrow is \emph{covered} if its two labels lie in a support with
five labels. \Cref{prop:small} follows from two statements about
arrangements satisfying the sign rule.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $x\to y$ is an arrow and no proper support contains $x$ and
$y$, then the arrangement is equivalent to $\Hfive$, $\Hna$, $\Hnb$ or
$\Hth$. The agreement graphs of $\Hna$, $\Hnb$ and $\Hth$ contain
triangles.
\item If the agreement graph contains a triangle and no proper support
contains a triangle, then some arrow is not covered.
\end{enumerate}
Indeed, let the arrangement be as in \Cref{prop:small}, let $x\to y$
be an arrow that is not covered, and let $S$ be a support that is
minimal among the supports containing $x$ and $y$. By (a) the
restriction to $S$ is equivalent to one of the four arrangements. It
does not have five labels, since $x\to y$ is not covered. So it
contains a triangle, and $S$ is the set of all labels.

Both statements are proved by a computer search, which this section
describes. In (a) the \emph{prescribed} labels are $x$ and $y$; in (b)
they are the three labels of a triangle.

\subsection{Unique perfect matchings}\label{sec:unique}
Consider an arrangement as in (a) or (b) and its cubic graph. Delete
both slots of every prescribed label. The remaining spokes form the
only perfect matching of the remaining graph: a second one, together
with the prescribed spokes, would be a perfect matching of the cubic
graph with fewer spokes, and its support would be a proper support
containing the prescribed labels. The same holds after the slots of
any further labels are deleted, since a second perfect matching could
be completed by the deleted spokes.

We use a theorem of Kotzig \citep[Theorem~5.3.10]{LP86}: a connected
graph with exactly one perfect matching has a bridge that belongs to
this matching.

Call the prescribed labels and the labels deleted so far
\emph{placed}. On each row the slots of the unplaced labels between
two successive placed labels form a rim path. We keep a partition of
these paths into \emph{groups} such that every remaining spoke joins
two paths of one group. At the beginning there is one group, with at
most six paths. Two kinds of step place a further label.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If some path is a single vertex, place its label. In the group
of this path one path disappears and one is replaced by at most two.
\item Otherwise take a group that contains a path. Each of its paths
has at least two vertices and therefore meets at least two spokes.
Each component of the graph formed by the group has a spoke that is a
bridge of the component, by Kotzig's theorem. Each of the two paths
joined by this bridge meets a further spoke, so on each side of the
bridge there is a path of each row. A component thus has at least four
paths, and a group with at most six paths is connected. Place the
label of the bridge. The paths on the two sides of the bridge, the two
paths that met the bridge being replaced by their parts, form two new
groups. Each new group loses the paths of the other side, at least
two, and gains at most one path.
\end{enumerate}
In both cases every group still has at most six paths. Repeating the
steps places all labels. At each step the search tries every
possibility for the chosen gap or group.

\subsection{States}\label{sec:states}
A \emph{state} consists of the placed labels with their two cyclic
orders, of a \emph{width} $0$, $1$, $2$ or $3$ for each gap between
successive placed labels on each row, and of a group number for each
gap of positive width. Width $0$ or $1$ means that the gap contains
exactly so many slots of unplaced labels; width $2$ means a positive
even number and width $3$ an odd number that is at least three. A
state thus stands for arrangements of every size, and it is
\emph{complete} when all widths are zero.

Placing a label in a gap of width $w>0$ divides the gap into two gaps
of widths $u$ and $v$. All pairs $(u,v)$ with
\begin{equation}\label{eq:split}
  u+1+v\ge w,\qquad u+1+v\equiv w\pmod 2
\end{equation}
are tried, with equality in the first condition if $w=1$. Every
division of an actual gap is of this form.

In (a) the prescribed labels are named $0$ and $1$ with $0\to1$. On
each row the gap from $0$ to $1$ has an even number of slots and the
gap from $1$ to $0$ an odd number. In (b) the labels of the triangle
are named so that $2\to1$, $1\to0$ and $2\to0$. Then $d_R(0,1)$ and
$d_R(0,2)$ are even and $d_R(2,1)$ is odd on each row $R$, so both
rows read $0,1,2$, and the three gaps have an odd, an odd and an even
number of slots. Taking both widths of the required parity for each
gap gives $16$ initial states in (a) and $64$ in (b). All gaps of
positive width have group number $0$.

Within a group the unplaced slots on the two rows are equal in number.
For each row add the widths of the gaps of the group. A state is
rejected if for some group the two sums differ in parity, or if they
differ and no gap of the group on the row with the smaller sum has
width $2$ or $3$. Let $b$ be the sum, over the groups, of the larger
of the two sums. The number of unplaced labels is at least $b$, and
$b=0$ exactly for complete states.

\subsection{Candidates}\label{sec:candidates}
A \emph{candidate} describes an unplaced label. It consists of one gap
on each row, the two gaps being in the same group, and, for each of
them, of the parity of the distance from the placed label before the
gap to the new label. This parity is odd in a gap of width $1$. In a
gap of width $2$ or $3$ both parities are possible, and slots of both
parities occur there.

Cut both rows at the label $0$. The widths give the parity of the
position of every placed label, and with the parities just mentioned
the parity $c$ of the position of a candidate on each row. On a row,
give the placed label of rank $j$ the key $2j$ and a candidate in the
gap after it the key $2j+1$, where the ranks start at $0$. For two
labels with distinct keys $q$ and $q'$ and position parities $c$ and
$c'$, the distance from the first forwards to the second has parity
\begin{equation}\label{eq:key}
  c+c'+[q'<q]\pmod 2 .
\end{equation}
Hence the arrows between a candidate and the placed labels, and the
supports that consist of a candidate and placed labels, are determined
by the state. Every singleton is a support. A set of at least two
labels read from one of its members is a support exactly when the
distances from that member to the others are alternately odd and even
on each row, ending with an even one.

A candidate $y$ is discarded in each of the following cases.
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item Some two placed labels $s$ and $t$ satisfy $y\to s\to t\to y$.
\item Some support consisting of $y$ and placed labels violates
\eqref{eq:sign}. By \Cref{lem:agreement} this is tested by counting
the edges of the agreement graph on the support.
\item In (b) only: some support consisting of $y$ and placed labels
contains a triangle and either omits a placed label or occurs in a
state with $b>1$. Such a support is a proper support of the
arrangement.
\end{enumerate}
By \Cref{lem:agreement} and by the hypotheses of (a) and (b), no label
of an arrangement in question is discarded. The tests remain valid
when further labels are placed, because the parities and the relative
positions they use are fixed.

\subhd{Covered arrows in (b)}
Statement (b) is proved by contradiction: we suppose that every arrow
is covered. Name the labels of a five-label support $0,\ldots,4$ in
the order of $\rA$, starting at the tail of an arrow. The order on
$\rB$, read from $0$, is one of $24$. The sign rule for the five
labels asks for an even permutation, and no three of the labels may
form a directed triangle. A head of an arrow from $0$ stands at an odd
position on both rows. This leaves four \emph{patterns}:
\[
\begin{array}{l@{\qquad}cccc}
\text{order on }\rB & 02431 & 03241 & 04132 & 04213\\
\text{head} & 3 & 3 & 3 & 1
\end{array}
\]
An arrow between a placed label and a second label, which is placed or
a surviving candidate, is tested as follows. If the tail is placed,
read both rows from the tail. Try each pattern, with the tail as its
label $0$ and the head as the head of the pattern, and every choice of
placed labels or surviving candidates for the other three labels of
the pattern. A choice is accepted under two conditions.
\begin{enumerate}[label=\textup{(V\arabic*)}]
\item On each row the distance from the tail to each of the four other
labels has the parity of the position of that label in the pattern,
and the keys of the four labels are in the order of the pattern. Two
of them may have the same key only in a gap of width $2$ or $3$; the
same candidate may then be used for both.
\item For any two of the four labels that are joined by an arrow of
the pattern, say $x\to y$, there is no placed label $t$ with
$y\to t\to x$.
\end{enumerate}
If the head is placed and the tail is a candidate, reverse both rows
and all arrows and apply the same test. A five-label support covering
the arrow gives an accepted choice. Named as above, it is one of the
four patterns; the distances between its successive labels are odd,
which gives the parities in (V1) and the arrows of the pattern; and
(V2) holds by \Cref{lem:agreement}(iv).

A state is rejected if some arrow between two placed labels has no
accepted choice. A candidate is discarded if the arrow between it and
some placed label has no accepted choice. Discarding candidates can
invalidate other choices, so the test is repeated until nothing
changes. No label of an arrangement in question is discarded: the
first such label to be discarded would have, for each of its arrows, a
covering support made of placed labels and labels not yet discarded.

In both searches a state is also rejected if, on some row, some gap
and some parity of slots that occurs in it are no longer represented
by a candidate.

\subsection{The search}\label{sec:search}
New labels are numbered in the order in which they are placed.
A division $(u,v)$ in \eqref{eq:split} agrees with the candidate on
that row if $u+1$ has the chosen distance parity.
The search starts at each initial state and proceeds recursively.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item Apply the tests of \Cref{sec:states,sec:candidates}. If the
state is rejected, return. If it is complete, record its two orders
and return.
\item If some gap has width $1$, choose such a gap for which the number
of candidates using it is least, preferring a gap of $\rA$ and then
the gap whose preceding placed label has the least number. For each
candidate using this gap and each division \eqref{eq:split} of its
other gap that agrees with the parity of the candidate, place the
candidate. The new gaps keep the group number. Visit the new state.
\item Otherwise take the group with the least number among those
containing a gap. For each candidate in this group and each pair of
divisions of its two gaps agreeing with the candidate on both rows,
place the candidate. Then distribute the
gaps of the group between two new groups in every way such that the
two parts of the divided gap of $\rA$ lie in the first group and the
two parts of the divided gap of $\rB$ in the second, the first group
contains an undivided gap of $\rB$, and the second an undivided gap
of~$\rA$. The first group keeps the group number, and the second
receives the number of the new label. Visit each new state.
\end{enumerate}
With $k$ labels placed, all group numbers are less than $k$.
They are initially zero, (R2) preserves them, and (R3) assigns $k$
to the new group. Thus this number is always available.

Every support containing a new label is tested by (T2) at the state in
which its last label is a candidate. By \Cref{sec:unique} and by the
remarks following the tests, every arrangement satisfying the
hypotheses of (a), or those of (b) with all arrows covered, is
recorded: at each visited state that represents it, the state is not
rejected, and one of the states visited from it represents the
arrangement as well. The search also visits states that represent no
arrangement.

\subsection{Results}\label{sec:results}
In search (a) $86{,}971$ states are visited, and $34$ of them are
complete. No state with more than $14$ placed labels survives the
tests. The complete states give $34$ different arrangements with a
distinguished arrow, of sizes $5$, $9$ and $13$. Each of them is
equivalent to one of $\Hfive$, $\Hna$, $\Hnb$ and $\Hth$, where the
equivalence is decided by comparing position vectors: the vectors of
the arrangements equivalent to that of a vector $p$ of length $m$ are
\[
  \bigl(\epsilon\,(p_{i+\epsilon j}-p_i)\bmod m\bigr)_{0\le j<m}
  \qquad(0\le i<m,\ \epsilon=\pm1)
\]
and the inverses of these, viewed as permutations. The numbers are as
follows.
\[
\begin{array}{l@{\qquad}cccc}
\toprule
 & \Hfive & \Hna & \Hnb & \Hth\\
\midrule
\text{complete states} & 4 & 6 & 12 & 12\\
\text{triangles in the agreement graph} & 0 & 5 & 2 & 12\\
\bottomrule
\end{array}
\]
The triangles are counted from the definition of the agreement graph.
This proves (a).

In search (b) $11{,}908{,}977$ states are visited, and none of them is
complete. The numbers of states that pass all tests, by the number of
placed labels, are
\[
\begin{array}{l@{\qquad}rrrrrrr}
\toprule
\text{placed} & 3&4&5&6&7&8&9\\
\text{states} & 40&791&8044&37198&100365&91084&44265\\
\midrule
\text{placed} & 10&11&12&13&14&15&\\
\text{states} & 12642&2633&733&158&34&0&\\
\bottomrule
\end{array}
\]
so the search ends by itself when fifteen labels are placed. Hence no
arrangement satisfies the hypotheses of (b) with every arrow covered.
This proves (b), and with it \Cref{prop:small}.

\section{Extending a colouring through the gaps}\label{sec:win}

Let $H$ be a support of $G$ with $m\ge3$ labels. Its labels are the
\emph{anchors}, and the other labels of $G$ are the \emph{outside}
labels. Let $G_H$ be the cubic graph of the restriction to $H$. Each
link of the restriction stands for a path of a rim of $G$ between the
slots of two successive anchors. This path has odd length, and its
inner vertices form a \emph{gap}, which has an even number of slots,
possibly none. Cut both rows at one anchor, called the anchor $0$, and
count the anchors of each row from this one. We write $\rA j$ and
$\rB j$, for $1\le j\le m$, for the gap after the $j$-th anchor of the
row, and also for the corresponding link of the restriction. Thus
$\rB1$ follows the anchor $0$ on $\rB$ and $\rB m$ ends at it. Gap
numbers refer to places on a row, whereas anchors are named by their
labels.

Pair the slots of each gap consecutively from its beginning. The pairs
are the \emph{dominoes}; each has a \emph{first} and a \emph{second}
slot. Two outside labels are \emph{mates} on a row if their slots on
that row form a domino. Every outside label has one mate on each row,
so the outside labels fall into \emph{outside circuits} along which
the mates on $\rA$ and on $\rB$ alternate. Two labels that are mates
on both rows would form a common link, and an outside circuit with
four labels would be an alternating square. Hence every outside
circuit has at least six labels.

\begin{lemma}\label{lem:missing}
Suppose that $G_H$ has a Tait colouring such that, for each outside
circuit, the links whose gaps contain slots of the circuit receive at
most two colours. Then $G$ has a Tait colouring.
\end{lemma}

\begin{proof}
For each outside circuit choose a colour absent from the links whose
gaps it meets, and give this colour to the spokes of its labels. Let a
link have colour $\lambda$. On the path of $G$ that it stands for,
give the colour $\lambda$ to the edges outside the dominoes and to the
edge inside each domino the colour different from $\lambda$ and from
the colour of the two spokes at the domino; these two spokes belong to
one outside circuit. The spokes at the anchors keep their colours. At
every vertex the three colours are distinct.
\end{proof}

\subsection{Windows}\label{sec:windows}
As all gaps are even, the $j$-th anchor of a row stands at a position
of parity $j-1$, counted from the anchor $0$, the first slot of a
domino in the gap $j$ at a position of parity $j$, and the second slot
at a position of parity $j+1$. The \emph{type} of an outside label
records, for each row, its gap and whether its slot is the first or
the second of its domino. We encode this for each row by the
\emph{slot code} $2j-2$ for a first slot and $2j-1$ for a second slot
of the gap $j$.

A \emph{window} of length $k$ describes $k$ distinct labels
$x_0,\ldots,x_{k-1}$ that follow each other on an outside circuit. It
consists of the row on which $x_0$ and $x_1$ are mates, of the types
of the $k$ labels, and of the order in which the $k$ labels stand on
each row, read from the anchor $0$. Consecutive labels of the window
are mates alternately on the two rows; for $k=1$ the window names the
row on which $x_0$ and the next label of the circuit are mates. The
data are required to be consistent: the orders agree with the gaps,
and two labels that are mates on a row have the same gap there, a
first and a second slot, and stand next to each other in this order
among the labels of the window. Types may repeat. Nothing is asked of
the last label and the first together, also when the window contains
all labels of its circuit.

A window determines the two orders of the anchors and its labels and
the parities of all their positions. Hence it determines which sets of
anchors and labels of the window are supports of $G$. They are the
sets of odd size whose position parities alternate in each linear
order read from anchor $0$. The first and last parities agree, so the
distance across the cut is odd as well. For each of these supports
\eqref{eq:sign} can be evaluated from the two orders. A
window is \emph{admissible} if all these supports satisfy
\eqref{eq:sign}. Every window that occurs in $G$ is admissible.

The admissible windows are generated by length. Those of length $1$
are found by trying all types and both rows. A window of length $k$ is
extended by a label $x_k$ as follows. On the row on which $x_{k-1}$
and $x_k$ are mates, $x_k$ has the gap of $x_{k-1}$ and the other kind
of slot, and it stands immediately after $x_{k-1}$ if its slot is a
second slot and immediately before $x_{k-1}$ otherwise. On the other
row all slot codes are tried, and all places among the earlier labels
of the same gap that do not separate two mates. The extension is kept
if it is admissible. An initial or a final part of an admissible
window is admissible, so this produces all admissible windows.

For $l\ge2$ the \emph{window graph} of length $l$ is the directed
graph whose vertices, called \emph{states}, are the admissible windows
of length $l-1$, and in which each admissible window of length $l$ is
an arc from the window of its first $l-1$ labels to the window of its
last $l-1$ labels. An arc changes the row on which the first two
labels are mates, so there are no loops. We call a strongly connected
component \emph{nontrivial} if it has at least two states. An outside
circuit has at least six labels. For $l\le6$, in either sense of
traversal, its successive windows of length $l$ form a closed walk in
the window graph. The states on this walk lie in one nontrivial
component, and every gap that contains a slot of the circuit is a gap
of some label of some state of this component.

\begin{lemma}\label{lem:easy}
No support of $G$ has a restriction equivalent to $\Hna$ or to $\Hth$.
\end{lemma}

\begin{proof}
Let $H$ be such a support. Reversing both rows of $G$ or exchanging
them preserves the sign rule, so we may assume that the anchors,
suitably named, stand as in $\Hna$ or $\Hth$. Form the window graph of
length four. The numbers of admissible windows and of nontrivial
components are as follows.
\[
\begin{array}{c@{\qquad}rrrr@{\qquad}c}
\toprule
\text{length} & 1 & 2 & 3 & 4 & \text{nontrivial components}\\
\midrule
\Hna & 232 & 668 & 820 & 816 & 16\\
\Hth & 320 & 984 & 1676 & 2456 & 9\\
\bottomrule
\end{array}
\]
For $\Hna$ the labels of the states of each nontrivial component lie
in one gap of $\rA$ and one gap of $\rB$. The same holds for $\Hth$,
except for two components, whose labels lie in the gaps $\rA2$,
$\rA4$, $\rB11$ and $\rB13$. The following rows give Tait colourings
of $G_H$ with colours $1,2,3$: the colours of the spokes in the order
of the labels, and the colours of the links $\rA1,\ldots,\rA m$ and
$\rB1,\ldots,\rB m$.
\[
\begin{array}{c@{\qquad}ccc}
\toprule
 & \text{spokes} & \rA & \rB\\
\midrule
\Hna & \rs{332233213} & \rs{213121321} & \rs{212313121}\\
\Hth & \rs{3321123113312} & \rs{2132312321231} & \rs{1213231232132}\\
\bottomrule
\end{array}
\]
In the colouring for $\Hth$ the links $\rA2$, $\rA4$, $\rB11$ and
$\rB13$ have the colours $1,2,1,2$. So in both cases the links met by
any outside circuit receive at most two colours, and
\Cref{lem:missing} gives a Tait colouring of $G$, which has none.
\end{proof}

\section{The choice of nine anchors}\label{sec:nine}

By \Cref{prop:small} and \Cref{lem:easy}, the support $H$ of
\Cref{sec:min} has a restriction equivalent to $\Hnb$. The two rows of
$\Hnb$ are
\begin{equation}\label{eq:H}
  \rA=0\,1\,2\,3\,4\,5\,6\,7\,8,\qquad \rB=0\,6\,1\,8\,3\,7\,5\,2\,4 .
\end{equation}
A \emph{copy} of $\Hnb$ in $G$ is a support of $G$ whose labels are
named $0,\ldots,8$ so that its restriction reads as in \eqref{eq:H},
possibly after reversing both rows of $G$, exchanging them, or both.
The \emph{length} of a gap of a copy is the length of the rim path
that the gap stands for, that is, the number of its slots plus one. We
choose a copy for which the vector of the lengths of the eight gaps
\begin{equation}\label{eq:lex}
  \rA2,\ \rA6,\ \rA4,\ \rA9,\ \rB2,\ \rB7,\ \rB4,\ \rB9
\end{equation}
is lexicographically least, and we reverse or exchange the rows of
$G$ so that the anchors of this copy stand as in \eqref{eq:H}. From
now on $H$ denotes this copy.

The eight gaps in \eqref{eq:lex} belong to two alternating squares of
$\Hnb$ (Figure~\hyperlink{gp:fig:nine}{1}): the labels $1,2,5,6$ with
the links $\rA2$, $\rA6$, $\rB2$, $\rB7$, and the labels $0,3,4,8$
with the links $\rA4$, $\rA9$, $\rB4$, $\rB9$. A gap is
\emph{occupied} if it contains a slot. If the four gaps of one of the
two squares were all unoccupied, the square would be an alternating
square of $G$. Hence
\begin{equation}\label{eq:squares}
  \text{each of }\set{\rA2,\rA6,\rB2,\rB7}\text{ and }
  \set{\rA4,\rA9,\rB4,\rB9}\text{ contains an occupied gap.}
\end{equation}

\begingroup
\makeatletter\let\@gp@floatpage\relax\makeatother
\begin{figure}[htbp]
\hypertarget{gp:fig:nine}{}%
\centering
\begin{tikzpicture}[x=1.28cm,y=1cm,
 anchorpoint/.style={circle,minimum size=5.4mm,inner sep=0pt,
   draw=black!70,fill=white,font=\small},
 rail/.style={line width=.75pt,black!55},
 first/.style={draw=ink,line width=1.35pt},
 second/.style={draw=accent,line width=1.35pt},
 spoke/.style={preaction={draw=white,line width=3.0pt}},
 gname/.style={font=\scriptsize,fill=white,inner sep=1.5pt}]
\foreach \i in {0,...,8} {
 \coordinate (T\i) at (\i,2.4);
 \coordinate (U\i) at (\i,0);
}
\draw[rail] (T0)--(T8) (U0)--(U8);
\draw[first] (T1)--(T2) (T5)--(T6) (U1)--(U2) (U6)--(U7);
\draw[second] (T3)--(T4) (U3)--(U4);
\draw[second,rounded corners=3mm] (T8)--(8,3.22)--(0,3.22)--(T0);
\draw[second,rounded corners=3mm] (U8)--(8,-.82)--(0,-.82)--(U0);
\draw[rail,spoke] (T7)--(U5);
\foreach \i/\j in {1/2,2/7,5/6,6/1}
 \draw[first,spoke] (T\i)--(U\j);
\foreach \i/\j in {0/0,3/4,4/8,8/3}
 \draw[second,spoke] (T\i)--(U\j);
\foreach \i/\j in {0/0,1/6,2/1,3/8,4/3,5/7,6/5,7/2,8/4}{
 \node[anchorpoint] at (T\i) {\i};
 \node[anchorpoint] at (U\i) {\j};
}
\foreach \i/\j in {1.5/2,5.5/6}\node[gname,text=ink] at (\i,2.7) {$\rA\j$};
\foreach \i/\j in {1.5/2,6.5/7}\node[gname,text=ink] at (\i,-.3) {$\rB\j$};
\node[gname,text=accent] at (3.5,2.7) {$\rA4$};
\node[gname,text=accent] at (3.5,-.3) {$\rB4$};
\node[gname,text=accent] at (4,3.22) {$\rA9$};
\node[gname,text=accent] at (4,-.82) {$\rB9$};
\end{tikzpicture}
\caption{The graph of $\Hnb$, with the row $\rA$ above and $\rB$
below. Equal numbers mark the two ends of a spoke. The two alternating
squares are drawn with thick lines, and their eight links are named.}
\end{figure}
\endgroup
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:nine}{}\fi

\subhd{The comparison of lengths}
The minimal choice is used through the following test. Suppose that,
besides the anchors, some outside labels are given with their types
and with their orders on both rows; in the applications there are six
of them. As in \Cref{sec:windows} this determines the supports among
the anchors and the given labels. If some support with nine or thirteen labels has a
restriction equivalent to $\Hna$ or $\Hth$, the configuration is
rejected, by \Cref{lem:easy}. Each support with nine labels and each
way of naming its labels that makes it a copy of $\Hnb$ is examined as
follows.

The slots of the anchors and of the given labels divide each row into
\emph{elementary intervals}, fifteen on each row when six labels are
given. Every elementary
interval has positive length. An elementary interval is \emph{known to
be a unit} if it lies between two slots that the configuration
specifies as a domino. The length of a gap, of the chosen copy or of
the proposed one, is the sum of the lengths of a set of elementary
intervals of one row. Compare the two copies gap by gap in the order
\eqref{eq:lex}.
\begin{itemize}
\item If the two sets of elementary intervals coincide, or if each of
them consists of one interval known to be a unit, the two lengths are
equal; pass to the next gap.
\item If the set of the proposed copy is a proper subset of the set of
the chosen copy, or if it consists of one interval known to be a unit
and the set of the chosen copy has at least two intervals, the
proposed length is smaller. The proposed copy then has a
lexicographically smaller vector, and the configuration is rejected.
\item In every other case the examination of this copy stops.
\end{itemize}
A configuration that occurs in $G$ is not rejected.

\subhd{Four alternatives}
For two strings $I$ and $J$ of gap numbers we write $I/J$ for the
statement that every occupied gap of $\rA$ has its number in $I$ and
every occupied gap of $\rB$ has its number in $J$. The gaps named need
not be occupied.

\begin{proposition}\label{prop:reduction}
For the copy $H$ chosen above, one of the three statements
\[
  \tower{1289}{23489},\qquad \tower{13456}{6789},\qquad
  \tower{789}{256}
\]
holds, or every outside label has one of the fifteen types of
Table~\hyperlink{gp:tab:fifteen}{1}.
\end{proposition}

\begin{table}[htbp]
\hypertarget{gp:tab:fifteen}{}%
\centering
\begin{tabular}{@{}ccc@{\qquad\quad}ccc@{}}
\toprule
gap & first slot & second slot & gap & first slot & second slot\\
\midrule
$\rA4$ & $p$ & $P$ & $\rB2$ & $s$ & $S$\\
$\rA7$ & $q,\ d,\ e$ & $Q,\ f$ & $\rB5$ & $r,\ d,\ j$ & $R,\ y$\\
$\rA8$ & $r$ & $R,\ j,\ k$ & $\rB6$ & $q$ & $Q,\ e,\ k$\\
$\rA9$ & $s,\ z$ & $S,\ y$ & $\rB7$ & $p,\ z$ & $P,\ f$\\
\bottomrule
\end{tabular}
\par\vspace{8pt}
\caption[][5mm]{The fifteen types. Each letter names one type and
stands at its slot on each row. For example, a label of type $y$ has a
second slot in $\rA9$ and a second slot in $\rB5$.}
\end{table}
\ifnum\value{table}=1\relax\else
  \PackageError{graph-puzzles}{Check references to tab:fifteen}{}\fi

\Cref{prop:reduction} is proved in \Cref{sec:close}. The next two
sections show that each of its four alternatives is impossible.

\Needspace{12\baselineskip}
\section{Three edge cuts}\label{sec:cut}

In this section the colours are $0,1,2$, and $S_i$ denotes the spoke
with label $i$. Let $K$ be a set of slots of anchors and $X$ the set
of all other vertices of $G$. In each case below, all gaps between two
slots of $K$ that are successive on a row are unoccupied, so the
subgraph of $G$ induced by $K$ is known. The edges between $K$ and $X$
are the \emph{terminals}. A terminal is either a spoke $S_i$ or the
edge at a slot of $K$ on the rim path that a link $\rA j$ or $\rB j$
stands for; we name it by the spoke or the link. The terminals are
taken in a fixed order.

An \emph{exterior colouring} assigns colours to the edges with an end
in $X$ so that the three edges at each vertex of $X$ have distinct
colours; a \emph{$K$-colouring} is defined in the same way for $K$.
The \emph{word} of such a colouring lists the colours of the
terminals. A word is \emph{normalised} by renaming the colours as
$0,1,2$ in the order of their first occurrence. If an exterior
colouring and a $K$-colouring have the same normalised word, then,
after a permutation of the colours of one of them, they form a Tait
colouring of $G$.

Exterior colourings are obtained in two ways.
\begin{itemize}
\item Give the colour $2$ to all spokes with an end in $X$, and
alternate the colours $0$ and $1$ along each segment of a rim that
joins two successive slots of $K$ through $X$. The two terminals of
such a segment have the same colour if and only if the segment passes
an even number of vertices of $X$. The gaps have even numbers of
slots, so this parity is that of the number of anchors passed.
\item Regard the $K$-end of each terminal as a separate leaf. In an
exterior colouring the edges of two given colours form
circuits and paths, and the paths join in pairs the terminals of these
two colours. A set containing more than half of these terminals
contains both ends of one of the paths. Exchanging the two colours
along this path gives an exterior colouring whose word has changed
exactly at these two terminals. As the path is unknown, every pair of
terminals in the set has to be considered.
\end{itemize}

\begin{lemma}\label{lem:ordinary}
If one of the three statements $\tower{1289}{23489}$,
$\tower{13456}{6789}$, $\tower{789}{256}$ of \Cref{prop:reduction}
holds, then $G$ has a Tait colouring.
\end{lemma}

\begin{proof}
The next table gives, for each statement, the labels of the slots of
$K$ on $\rA$ and on $\rB$, the order of the terminals, and the word of
the exterior colouring of the first kind, which we call the
\emph{initial word}.
\[
\begin{array}{c@{\quad}cc@{\quad}l@{\quad}c}
\toprule
\text{statement} & K\cap\rA & K\cap\rB & \text{terminals} &
  \text{initial word}\\
\midrule
\tower{1289}{23489} & 234567 & 2357 &
  S_4\ S_6\ \rB8\ \rB4\ \rA8\ \rA2 & \rs{220110}\\
\tower{13456}{6789} & 0678 & 013678 &
  S_1\ S_3\ \rA1\ \rA6\ \rB6\ \rB9 & \rs{220110}\\
\tower{789}{256} & 012345 & 0123458 &
  S_8\ \rA6\ \rA9\ \rB1\ \rB2\ \rB5\ \rB6 & \rs{2011001}\\
\bottomrule
\end{array}
\]
In each row the gaps between successive slots of $K$ are excluded by
the statement. For example, in the first row these are the gaps
$\rA3,\ldots,\rA7$ and $\rB5,\rB6,\rB7$. The initial words follow from
the parity rule: in the first row the segment from the anchor $7$ to
the anchor $2$ of $\rA$ passes the three anchors $8,0,1$, and the
segment from $2$ to $3$ of $\rB$ passes the five anchors $4,0,6,1,8$,
so in both pairs of terminals the colours differ. The other two rows
are similar.

Number the terminals from $0$. In the first two rows the initial word
is normalised to $\rs{001221}$. The terminals of colours $0$ and $2$
are $0,1,3,4$. Three of them are $0,1,3$, so we may exchange the
colours $0$ and $2$ along a path joining two of the terminals $0,1,3$.
The pairs $\set{0,3}$ and $\set{1,3}$ give the normalised words
$\rs{012102}$ and $\rs{012012}$, and the pair $\set{0,1}$ gives
$\rs{001001}$. In the last word all six terminals have the colours $0$
and $1$, and we exchange these two colours along a path joining two of
the four terminals $0,1,2,4$. The six pairs, in lexicographic order,
give the last six words of the following table. For each of the eight
words and each of the first two statements, the table gives a
$K$-colouring with this word by the colours of $S_0,\ldots,S_8$; a dot
marks a spoke with no end in $K$.
\[
\begin{array}{c@{\qquad}cc}
\toprule
\text{word} & \tower{1289}{23489} & \tower{13456}{6789}\\
\midrule
\rs{012102} & \rs{..000211.} & \rs{10.1..211}\\
\rs{012012} & \rs{..110210.} & \rs{10.1..201}\\
\midrule
\rs{000110} & \rs{..100000.} & \rs{10.0..000}\\
\rs{011110} & \rs{..200210.} & \rs{20.1..002}\\
\rs{010100} & \rs{..100111.} & \rs{10.1..011}\\
\rs{010001} & \rs{..210211.} & \rs{20.1..112}\\
\rs{011011} & \rs{..220110.} & \rs{20.1..102}\\
\rs{000011} & \rs{..220000.} & \rs{20.0..200}\\
\bottomrule
\end{array}
\]
The colours of the rim edges of $K$ are determined by the word and the
spokes: along each rim path of $K$, starting from a terminal, every
further edge has the colour different from the preceding edge and from
the spoke at their common vertex. In each case the colours so obtained
are defined, and the last edge has the colour that the word prescribes.

In the third row the initial word is normalised to $\rs{0122112}$. The
terminals of colours $0$ and $1$ are $0,1,4,5$, and we exchange these
colours along a path joining two of the terminals $0,1,4$:
\[
\begin{array}{l@{\qquad}ccc}
\toprule
\text{pair} & \set{0,1} & \set{0,4} & \set{1,4}\\
\text{word} & \rs{0122002} & \rs{0011201} & \rs{0011021}\\
\text{spokes} & \rs{110210..0} & \rs{002102..0} & \rs{012002..0}\\
\bottomrule
\end{array}
\]
Again each word is the word of the $K$-colouring given by the spokes.
In every case the exterior colouring obtained has the word of some
$K$-colouring, so $G$ has a Tait colouring.
\end{proof}

\section{The fifteen types}\label{sec:fifteen}

\begin{lemma}\label{lem:fifteen}
If every outside label has one of the types of
Table~\hyperlink{gp:tab:fifteen}{1}, then there are no outside labels.
\end{lemma}

\begin{proof}
We first show that, for each of the four pairs of types $(p,P)$,
$(q,Q)$, $(r,R)$ and $(s,S)$, no label of the lower-case type precedes
a label of the upper-case type on both rows. Suppose that $x$ and
$x'$ are such labels. They have a first and a second slot in the same
gap on each row, so the position parities of $H\cup\set{x,x'}$
alternate on both rows and this set is a support. In the two orders of
this support $x$ and $x'$ are neighbours and stand in the same order.
Hence the two orders have as many inversions as those of $H$, modulo
two. But \eqref{eq:sign} gives opposite signs for supports with nine
and with eleven labels.

Next we show that no label has type $y$. Suppose that $x$ is such a
label. Its slot on $\rA$ lies in $\rA9$, so $\rA9$ is occupied; let
$u$ be the label of the first slot of $\rA9$. Its type is $s$ or $z$.
If it is $s$, the mate of $u$ on $\rB$ has a second slot in $\rB2$ and
so has type $S$. It follows $u$ on $\rB$, and also on $\rA$, where $u$
is the first label of the gap that contains both. This was excluded
above. Hence $u$ has type $z$. Suppose that some label $v$ of type $f$
follows $u$ in $\rB7$. By Table~\hyperlink{gp:tab:fifteen}{1} the
seven labels $0,5,7,8,u,v,x$ stand in the orders
\[
  0,\ 5,\ v,\ 7,\ 8,\ u,\ x\qquad\text{and}\qquad
  0,\ 8,\ x,\ 7,\ 5,\ u,\ v
\]
on $\rA$ and on $\rB$. The position parities of $v$, $u$ and $x$ are
even, odd and even on both rows, so in both lists the parities
alternate, beginning and ending with an even one. Thus the seven
labels form a support. The second list has ten inversions with respect
to the first, whereas \eqref{eq:sign} requires an odd number. Hence no
label of type $f$ follows $u$ in $\rB7$. The last slot of $\rB7$ is a
second slot, and it follows $u$; its label $w$ therefore has type $P$.
The mate of $w$ on $\rA$ has a first slot in $\rA4$ and so has type
$p$. It precedes $w$ on $\rA$, and also on $\rB$, where $w$ is the
last label of the gap $\rB7$ that contains both. This is impossible,
so no label has type $y$.

The remaining types are removed one after another by the first
paragraph. If $\rA8$ were occupied, its first label would have type
$r$, and the mate of this label on $\rB$ would have a second slot in
$\rB5$, hence type $R$, and would follow it on both rows. So $\rA8$ is
unoccupied, and no label has type $r$, $R$, $j$ or $k$. Then no label
has a second slot in $\rB5$, so $\rB5$ is unoccupied and the type $d$
is absent. If $\rB2$ were occupied, its first label would have type
$s$, and the mate of this label on $\rA$ would have a second slot in
$\rA9$, hence type $S$, and would follow it on both rows. So $\rB2$ is
unoccupied; then no label has a second slot in $\rA9$, and $\rA9$ is
unoccupied. Now the types $s$, $S$ and $z$ are absent. If $\rB7$ were
occupied, its first label would have type $p$, and the mate of this
label on $\rA$ would have type $P$ and follow it on both rows. So
$\rB7$ and $\rA4$ are unoccupied, and the types $p$, $P$ and $f$ are
absent. Finally, if $\rB6$ were occupied, its first label would have
type $q$, and the mate of this label on $\rA$ would have a second slot
in $\rA7$, hence type $Q$, and would follow it on both rows. So $\rB6$
is unoccupied, and the types $q$, $Q$ and $e$ are absent as well.
\end{proof}

\section{Records of triples}\label{sec:close}

In this section we prove \Cref{prop:reduction}. Let $H$ be the copy of
$\Hnb$ chosen in \Cref{sec:nine}, and suppose that none of the three
statements of the proposition holds. As $G$ has no Tait colouring,
\Cref{lem:missing} shows that for every Tait colouring of $G_H$ some
outside circuit meets links of all three colours. The circuit may
depend on the colouring.

\subsection{Records and the initial relation}\label{sec:records}
Generate the admissible windows of lengths $1$ to $6$ for $\Hnb$ as in
\Cref{sec:windows}. To each window of length six apply the comparison
of lengths of \Cref{sec:nine}, with the elementary intervals between
the mates of its five dominoes known to be units, and discard the
windows that are rejected. Form the window graph of length six from
the remaining windows. A state, which has five labels, is
\emph{cyclic} if it lies in a nontrivial component. Every five
successive labels of an outside circuit give a cyclic state, because
the windows of length six that occur in $G$ are not rejected. The
numbers of admissible windows of lengths $1$ to $5$, of windows of
length six that are not rejected, and of cyclic states are
\[
\begin{array}{l@{\quad}rrrrrr@{\qquad}c}
\toprule
\text{length} & 1 & 2 & 3 & 4 & 5 & 6 & \text{cyclic states}\\
\midrule
\text{windows} & 296 & 1504 & 4970 & 14656 & 35116 & 46994 & 9494\\
\bottomrule
\end{array}
\]

For an outside label $x$ consider the triple formed by its mate on
$\rA$, the label $x$ itself and its mate on $\rB$, in this order. The
\emph{record} of the triple, which we call the record \emph{centred}
at $x$, consists of the three types and of the two orders in which the
three labels stand on the rows. A state with the labels
$y_0,\ldots,y_4$ contains the three triples centred at $y_1$, $y_2$
and $y_3$, each read in the sense that puts the mate on $\rA$ first.
We write $c(s)$ for the record centred at the middle label $y_2$ of a
state $s$. The cyclic states contain $861$ different records.

Let $D$ be the set of the records of the triples that occur in $G$.
This set is unknown. We define a symmetric relation $P$ on the $861$
records with $D\times D\subseteq P$.
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item $P$ contains every pair $(a,a)$ and every pair of records that
occur in one cyclic state.
\item For any other pair $\set{a,b}$ consider six distinct labels,
three with the record $a$ and three with the record $b$. On each row
take every order of the six labels that merges the orders given by $a$
and by $b$, has nondecreasing gap numbers, and in which the mates of
each of the two dominoes of this row stand next to each other. For
each pair of such orders, one for each row, test the sign rule on all
supports among the nine anchors and the six labels, and apply the
comparison of lengths with the four dominoes known to be units. The
pair $(a,b)$ belongs to $P$ if some pair of orders passes both tests.
\end{enumerate}
To see that $D\times D\subseteq P$, take two triples that occur in
$G$. If they share a label, their centres are at most two steps apart
on one outside circuit, so both lie among five successive labels of
this circuit, which form a cyclic state. Otherwise their six labels
are distinct, and the orders in which they stand in $G$ pass the tests
of (P2). Apart from the pairs $(a,a)$, step (P1) gives $5{,}838$
unordered pairs and step (P2) a further $165{,}160$.

\subsection{An operation on sets of states}\label{sec:operation}
Let $\Sigma$ be a set of cyclic states. The following three steps are
repeated until $\Sigma$ no longer changes.
\begin{enumerate}[label=\textup{(O\arabic*)}]
\item Take the subgraph of the window graph induced on $\Sigma$ and
its nontrivial components.
\item In each of these components, and for each of the two rows and
each of its two directions, mark types as follows. Initially no type
is marked. For a state of the component with labels $y_0,\ldots,y_4$,
mark the type of $y_2$ if every label of the state that lies in the
gap of $y_2$ on the row considered, and before $y_2$ in the direction
considered, has a marked type. Repeat this until no further type is
marked.
\item Keep in $\Sigma$ the states that lie in a nontrivial component
and all of whose five types are marked in each of the four markings
made in this component.
\end{enumerate}

\begin{lemma}\label{lem:operation}
Let $Z$ be an outside circuit with a sense of traversal. If $\Sigma$
contains every state formed by five successive labels of $Z$, then all
these states remain in $\Sigma$.
\end{lemma}

\begin{proof}
The states in question lie on a closed walk and hence in one
nontrivial component. Fix a row and a direction, and list the labels
of $Z$ in the order in which their slots stand on this row in this
direction, starting at the anchor $0$. For a label $x$ of $Z$ take the
state whose middle label is $x$. The labels of this state that lie in
the gap of $x$ before $x$ stand earlier in the list. By induction
along the list, the type of every label of $Z$ is marked. This holds
for each of the four markings, so the states are kept in (O3), and the
argument applies again in each repetition.
\end{proof}

The lemma applies to circuits of every length and to types that occur
several times.

\subsection{Conditioning on a record}\label{sec:conditioning}
For a record $a$ with $(a,a)\in P$ let $\Sigma_a$ be the set of cyclic
states $s$ with $(a,c(s))\in P$. Apply the operation of
\Cref{sec:operation} to $\Sigma_a$, and let $Q_a$ be the set of the
records $c(s)$ of the states that remain. For each nontrivial
component of the final set of states, collect the gaps of all labels
of its states. Replace $Q_a$ by the empty set in each of the following
cases.
\begin{enumerate}
\item $a\notin Q_a$.
\item For some Tait colouring of $G_H$, there is no component whose
gaps include links of all three colours.
\item The gaps of all components together satisfy one of the three
statements of \Cref{prop:reduction}, that is, they are contained in
the gaps named there.
\end{enumerate}
If $(a,a)\notin P$, put $Q_a=\varnothing$. In (ii) all Tait colourings
of $G_H$ are used; up to the names of the colours there are eight.

Suppose that $a\in D$. For every outside circuit and both senses of
traversal, the states formed by five successive labels belong to
$\Sigma_a$, because their records lie in $D$ and $D\times D\subseteq
P$. By \Cref{lem:operation} these states remain, and every record of
$D$ is the record $c(s)$ of such a state. Hence $D\subseteq Q_a$
before the three cases are applied. Case (i) does not occur. Neither
does (ii): for each Tait colouring of $G_H$ some outside circuit meets
links of all three colours, and its states lie in one component.
Neither does (iii): every occupied gap contains a slot of a label of
some outside circuit, so the gaps of the components include all
occupied gaps, and by assumption none of the three statements holds.
Consequently the replacement
\begin{equation}\label{eq:update}
  P\ \longleftarrow\ \set{(a,b): b\in Q_a\text{ and }a\in Q_b}
\end{equation}
keeps $D\times D\subseteq P$. It only removes pairs, since $b\in Q_a$
requires $(a,b)\in P$. The argument uses the existence of the records
of $D$ only; a record or a pair that remains in $P$ need not occur
in~$G$.

\subsection{The computation}\label{sec:rounds}
The replacement \eqref{eq:update} is repeated until $P$ no longer
changes. The following table gives, after each round, the number of
records $a$ with $(a,a)\in P$, the number of ordered pairs in $P$, and
the set of gaps of the labels of these records, encoded as the sum of
$2^{j-1}$ for the gaps $\rA j$ and of $2^{8+j}$ for the gaps $\rB j$.
\[
\begin{array}{c@{\qquad}rrr}
\toprule
\text{round} & \text{records} & \text{ordered pairs} & \text{gaps}\\
\midrule
 0 & 861 & 342857 & 262143\\
 1 & 660 & 109872 & 262143\\
 2 & 366 & 46948 & 262143\\
 3 & 218 & 20898 & 261597\\
 4 & 174 & 17054 & 261581\\
 5 & 168 & 16442 & 130509\\
 6 & 168 & 16442 & 130509\\
\midrule
 7 & 41 & 1417 & 58824\\
 8 & 35 & 1225 & 58824\\
 9 & 35 & 1225 & 58824\\
\bottomrule
\end{array}
\]
Every outside label is the centre of a record of $D$, and
$(a,a)\in P$ for $a\in D$. After round $6$ the number $130509$ encodes
the gaps $\rA1,\rA3,\rA4,\rA7,\rA8,\rA9$ and $\rB2,\ldots,\rB8$, so
the gaps $\rA2$, $\rA5$, $\rA6$, $\rB1$ and $\rB9$ are unoccupied.
Between rounds $6$ and $7$ this information is used once. The windows
of length six with a label in one of these five gaps are discarded,
and the comparison of lengths is applied again to the others, the
elementary interval between the two anchors of each of the five
unoccupied gaps now being known to be a unit as well. This leaves
$22{,}178$ windows. The states that are cyclic in their window graph
replace the cyclic states in the definition of $\Sigma_a$; the
relation $P$ of round $6$ is kept, and the rounds continue. The
windows that occur in $G$ are among those retained, so the arguments
of \Cref{sec:conditioning} remain valid.

After round $9$ there are $35$ records $a$ with $(a,a)\in P$. Encode a
type with slot codes $u$ on $\rA$ and $v$ on $\rB$ by $32u+v$. The
types of the centres of the $35$ records have the fifteen codes
\[
  204,\ 237,\ 392,\ 394,\ 395,\ 427,\ 429,\ 456,\ 488,\ 489,\ 491,\
  514,\ 524,\ 547,\ 553,
\]
which are the types $p,P,d,q,e,Q,f,r,j,R,k,s,z,S,y$ of
Table~\hyperlink{gp:tab:fifteen}{1}. Every outside label is the centre
of a record of $D$, so its type is one of these fifteen. This proves
\Cref{prop:reduction}.

\begin{proof}[Proof of \Cref{thm:main} and \Cref{cor:snarks}]
For rims of even length a Tait colouring was given in the
Introduction. Suppose that the theorem fails for rims of odd length,
and let $G$ be as in \Cref{sec:signs}. By \Cref{lem:triangle} its
agreement graph has a triangle, and by \Cref{prop:small} and
\Cref{lem:easy} some support has a restriction equivalent to $\Hnb$.
Choose the copy $H$ as in \Cref{sec:nine}. By \Cref{prop:reduction}
one of the three statements about the occupied gaps holds, or every
outside label has one of the fifteen types. \Cref{lem:ordinary}
excludes the three statements. In the remaining case
\Cref{lem:fifteen} shows that there are no outside labels, which
contradicts \eqref{eq:squares}. The corollary is a restatement of the
theorem for graphs without a Tait colouring.
\end{proof}

\section{The programs}\label{sec:programs}

The \href{https://github.com/gexahedron/graph-puzzles-lean/tree/e549a7b37fe35eb3469b1a8157c31a853a30a23d/papers/gp48}{programs and replay instructions}
are in \prog{papers/gp48} of the GitHub repository
\prog{gexahedron/graph-puzzles-lean}, revision \prog{e549a7b}.
With Python~3.10 or later and a C++17 compiler, run
\prog{python3 verify.py} in its \prog{programs} directory.
This runs the four primary checks below, including compilation of the
C++ sources, without input files.
\begin{itemize}
\item \prog{holes.py} performs the enumerations of \Cref{sec:tri}: the
pairs of orders on the cycles of lengths $5$ and $7$, the positions of
a further label, the words, and the $1{,}684$ arrangements.
\item \prog{supports.cpp} derives the four patterns and performs the
two searches of \Cref{sec:min}, including the comparison of the
complete states with $\Hfive$, $\Hna$, $\Hnb$ and $\Hth$.
\item \prog{windows.cpp}, with \prog{core.hpp}, generates the windows
of \Cref{sec:win}, finds the components for $\Hna$ and $\Hth$ and
checks the two colourings of \Cref{lem:easy}; for $\Hnb$ it applies
the comparison of lengths and carries out the computation of
\Cref{sec:close}.
\item \prog{terminal.py} checks the tables of \Cref{sec:cut} and the
codes and the inversions used in \Cref{sec:fifteen,sec:close}.
\end{itemize}

Three further checks were made. First, the searches of \Cref{sec:min}
and the computations of \Cref{sec:win,sec:nine,sec:close} were
programmed a second time from the written description, without
reference to the programs above (\prog{second\_search.cpp},
\prog{second\_easy.cpp} and \prog{second\_windows.cpp}, with
\prog{second\_core.hpp} for the window computations). All numbers
agree, including the numbers of visited
states, of surviving states for each number of placed labels and of
complete states in both searches of \Cref{sec:min}, the numbers of
windows, of components and of cyclic states, the $861$ records, the
numbers of pairs given by (P1) and (P2), every entry of the table of
rounds, and the fifteen final types.

Secondly, for each odd $n$ from $3$ to $17$, \prog{small.cpp}
generates all position vectors with $p_0=0$ satisfying the sign rule.
The rows are ordered and directed, and the starting label is
distinguished. We count the vectors before identifying any symmetries.
For $n=3,5,\ldots,17$ the counts are $1$, $6$, $50$, $394$,
$2{,}795$, $18{,}214$, $111{,}548$ and $654{,}501$. Each of
their graphs has a Tait colouring. In each arrangement every support that is
minimal among those containing a triangle has a restriction equivalent
to $\Hna$, $\Hnb$ or $\Hth$, every support that is minimal among those
containing the two labels of a given arrow has a restriction
equivalent to one of the four arrangements of statement~(a), and each
of the former restrictions has an arrow that is not covered within
that restriction. For odd $n$ from $3$ to $9$ the program also
decides, for every arrangement, by linear
algebra over the field with two elements whether its graph has a
Pfaffian orientation, and the answer agrees with \Cref{lem:sign}.

Thirdly, \prog{triangle.py} and \prog{cuts.py} repeat the enumerations
of \Cref{sec:tri} and the colourings of \Cref{sec:cut}, the latter by
listing all $K$-colourings.

The \href{https://github.com/gexahedron/graph-puzzles-lean/tree/e549a7b37fe35eb3469b1a8157c31a853a30a23d/GraphPuzzles/PfaffianPermutation}{Lean formalisation}
proves \Cref{thm:main,cor:snarks} from five explicit Boolean equalities.
Two express the searches of \Cref{sec:min}, two the window tests
of \Cref{lem:easy}, and one the computation for $\Hnb$ in
\Cref{sec:nine,sec:close}. The Lean kernel checks the deductions from
these equalities and proves \Cref{lem:triangle} without them.
A separate evaluation in compiled Lean returns true for all five.
The ancillary files include the five specifications, \prog{native.py}
and a Lean project pinned to the proof revision above.
\Needspace{6\baselineskip}
\begingroup
\setlength{\bibsep}{2pt}

\endgroup

\begin{thebibliography}{GRV26}
\bibitem[CH67]{CH67}%
  Gary Chartrand and Frank Harary.
  \href{https://www.numdam.org/item/AIHPB_1967__3_4_433_0/}{\emph{Planar permutation graphs}}.
  Ann. Inst. H. Poincar\'e Sect.~B \textbf{3}(4) (1967), 433--438.
\bibitem[GRV26]{GRV26}%
  Jan Goedgebeur, Jarne Renders and Steven Van Overberghe.
  \href{https://doi.org/10.1090/mcom/4247}{\emph{Generation of cycle permutation graphs and permutation snarks}}.
  Math. Comp., published online (2026).
\bibitem[LP86]{LP86}%
  L\'aszl\'o Lov\'asz and Michael D. Plummer.
  \href{https://doi.org/10.1016/S0304-0208(08)X7172-5}{\emph{Matching Theory}}.
  North-Holland Math. Stud. \textbf{121}, Ann. Discrete Math. \textbf{29}.
  North-Holland, Amsterdam (1986).
\bibitem[NT08]{NT08}%
  Serguei Norine and Robin Thomas.
  \href{https://doi.org/10.1007/s00493-008-2231-2}{\emph{Pfaffian labelings and signs of edge colorings}}.
  Combinatorica \textbf{28}(1) (2008), 99--111.
\bibitem[T06]{T06}%
  Robin Thomas.
  \href{https://doi.org/10.4171/022-3/47}{\emph{A survey of Pfaffian orientations of graphs}}.
  In: Proceedings of the International Congress of Mathematicians, Madrid 2006, Vol.~III, 963--984.
  Eur. Math. Soc., Z\"urich (2006).
\end{thebibliography}
\end{document}